\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={F-positivity for posets with interval feet},
  pdfauthor={Robert Barritz},
  pdfsubject={P-partitions, fundamental positivity, and interval windows},
  bookmarksnumbered=true}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\suppF}{\operatorname{supp}_{F}}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\LE}{\mathcal L}

\newcommand{\one}{\mathbf 1}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries
F-positivity for posets with interval feet\par}
\vspace{10pt}
{\normalsize Robert Barritz\par}
\vspace{3pt}
{\small Prepared with substantive AI assistance\par}
\vspace{7pt}
{\small Preprint \textperiodcentered{} Version 1
  \textperiodcentered{} 2 November 2026\par}
\end{center}
\vspace{2pt}

\begin{abstract}
Consider a poset generated by a fixed chain and additional elements whose
lower and upper attachments are specified by intervals of chain indices.
The additional elements may repeat an interval or be comparable through
the chain. For two such all-weak posets with the same chain length and
number of additional elements, we give a criterion equivalent both to
fundamental positivity of the difference of their $P$-partition generating
functions and to containment of their fundamental supports, even when only
the maximum-descent layer is compared. The criterion
compares the numbers of attachment intervals contained in every window.
Necessity is encoded by a product of interval sums in the maximum-descent
layer. For sufficiency, a self-contained constructive proof of a classical
integer-matrix criterion reduces the comparison to interval widenings and
exchanges. Each exchange,
in an arbitrary unchanged context, has a difference equal to the enumerator
of an explicitly labeled poset. This proves the window-count conjecture
formulated in the author's two-foot note within its stated all-weak domain.
\end{abstract}

\noindent\textbf{Assurance status.}
The principal results are provisional candidate theorems: complete written
proofs are supplied, supported by participating AI examination and exact
finite diagnostic checks. Those checks do not verify the unrestricted
claims. No human mathematical examination, formal verification, or
unrestricted mechanical verification of the new proof is recorded.
Before these results can be treated as established, their load-bearing
general arguments still need qualified human examination or applicable
mechanical verification. Repository deposition does not establish these claims.

\section{The comparison criterion}

For a naturally labeled finite poset $P$, let $K_P$ denote its all-weak
$P$-partition generating function. We write $P\leq_F Q$ if $K_Q-K_P$ has
nonnegative coefficients in the fundamental quasisymmetric basis. Relation
deletion gives a basic source of such comparisons. The present result
describes all comparisons in a family with one common chain and arbitrarily
many interval attachments.

Fix integers $k\geq3$ and $\ell\geq0$. A displayed member of the family has
spine
\[
 c_1<c_2<\cdots<c_k
\]
and distinct further vertices $e_1,\ldots,e_\ell$, called \emph{feet}.
Foot $e_i$ has an interval $[l_i,h_i]$ satisfying
\begin{equation}\label{eq:domain}
 0\leq l_i<h_i\leq k+1,\qquad h_i-l_i\geq2.
\end{equation}
The order is generated by the spine and
\begin{equation}\label{eq:generators}
 c_{l_i}<e_i\quad(l_i>0),\qquad e_i<c_{h_i}\quad(h_i\leq k).
\end{equation}
We retain every transitive consequence and impose no other generators.
Every inequality in the input enumerator is weak. An endpoint $0$ or $k+1$
means that the corresponding relation is absent, rather than that an extra
spine vertex is present. The interval multiset specifies the displayed
poset up to permutation of the feet. Repeated intervals are allowed and
still represent distinct vertices.

In particular, the feet need not form an antichain. For distinct feet,
\begin{equation}\label{eq:foot-comparison}
 e_i<e_j\quad\Longleftrightarrow\quad h_i\leq l_j.
\end{equation}
Indeed, a path between feet must leave the first at its upper endpoint and
enter the second at its lower endpoint. Detours through other feet only
advance the spine index. The converse follows directly through the spine.

For an integer window $[p,q]$ define
\begin{equation}\label{eq:window}
 C_P(p,q)=\#\{i:p\leq l_i,\ h_i\leq q\},
 \qquad 0\leq p\leq q\leq k+1.
\end{equation}
Thus $C_P$ counts foot intervals \emph{contained in} a window.
The fundamental support $\suppF(K_P)$ is the set of descent sets indexing
its nonzero fundamental coefficients; all posets compared below have
$n=k+\ell$ vertices.
Define also
\begin{equation}\label{eq:product}
 H_P(x_1,\ldots,x_k)=
      \prod_{i=1}^{\ell}(x_{l_i+1}+\cdots+x_{h_i-1}),
\end{equation}
with empty product $1$. Its monomial support records the multisets of
interior gaps obtainable by assigning one gap to each distinct foot.

\begin{theorem}\label{thm:main}
Let $P,Q$ satisfy \eqref{eq:domain}--\eqref{eq:generators}, with the same
$k\geq3$ and $\ell\geq0$. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C_P(p,q)\geq C_Q(p,q)$ for every integer window
      $0\leq p\leq q\leq k+1$;
\item $K_Q-K_P$ is fundamental-positive;
\item $\suppF(K_P)\subseteq\suppF(K_Q)$;
\item $\operatorname{supp}(H_P)\subseteq\operatorname{supp}(H_Q)$.
\end{enumerate}
\end{theorem}

The common chain length, common foot count, endpoint restrictions, and
absence of additional generators are part of the theorem. The auxiliary
labeled poset used in its proof will have strict relations and may have
endpoint distance one; it is a certificate for a difference, not another
input member of this all-weak family.
We retain $k\geq3$ to match the domain of the earlier window conjecture;
this lower bound is not asserted to be necessary for the argument.

\paragraph{Strategy.}
The two nontrivial implications use different features of the same intervals.
For necessity, the $\ell$-descent layer records independent choices of an
interior gap for each foot. A window count is the minimum number of those
choices forced into the window, so support containment gives (i).
For sufficiency, a padding argument converts (i) into a classical
fixed-margin matrix order. Its switches become interval widenings and
nested-to-crossed exchanges. The crux is that the exchange remains positive
with arbitrary other feet present. Conditioning on the spine gives an exact
cancellation, and an explicit ordinary labeling turns the surviving product
into a fundamental-positive enumerator.

\paragraph{Relation to earlier work.}
The closest comparison theorem is the corrected caterpillar criterion of
Lesnevich--McNamara \cite[Theorem 1.1]{LMcorrection}. For naturally labeled
caterpillars, whose feet are attached to the spine by at most one edge,
its items (1), (2), and (5) characterize fundamental positivity and
fundamental-support containment by componentwise containment of the
lexicographically sorted foot intervals. Their proposed enlargement
\cite[Section 7(3)]{LM} permits two-sided feet; these are Type~B in the
corrected arXiv version (Type~III in the original journal article).
Theorem~\ref{thm:main} treats this enlargement in the all-weak setting at a
common spine length and equal foot count. On the common caterpillar class,
both theorems characterize the same comparison relation, so the present
criterion recovers items (1), (2), and (5) of the corrected theorem. We do
not claim its additional all-strict monomial-basis equivalences.
The author's two-foot note
\cite[Conjecture 6]{Twofoot} formulates the window criterion in this larger
family and proves a restricted interacting case. Theorem~\ref{thm:main}
supplies the unrestricted argument within that conjecture's stated domain.

Two parts of the surrounding structure are already classical. The matrix
switch order used below is classical \cite[Section 3, Theorem 3.1]{Brualdi};
we give the needed construction rather than import its proof.
Equal-support rigidity is already a
consequence of Liu--Weselcouch's jump-pair invariant
\cite[Lemma 3.9]{LW}; we do not claim that consequence as new.
Lam--Pylyavskyy's cell-transfer theorem \cite[Theorem 4.2]{LP} is a
substantial antecedent for fundamental positivity of differences of products.
Here a single spine is shared and counted once, and arbitrary context feet
can interact with its interior. The direct product construction duplicates
the spine, while the proposed spine-plus-one-foot subposets need not be
convex when the omitted foot is two-sided. These observations explain why
that direct application does not prove our exchange identity; they do not
assert non-derivability from all possible cell-transfer constructions.
Related four-term relations for all-strict $P$-partition enumerators, with
arbitrary additional edges, appear in Alexandersson--Dai
\cite[Lemma 3.3]{AD}. Our certificate specifies an ordinary mixed labeling
for the interval exchange; the polynomial cancellation itself is not
claimed new.
The contribution claimed here is the uniform comparison criterion and its
contextual labeled-poset certificate, subject to the bounded source
assessment described in the supporting report.

\section{Fundamental expansions and the maximum-descent layer}

We recall the classical $P$-partition expansion originating in Stanley's
theory \cite{Stanley1972} and Gessel's quasisymmetric formulation
\cite{Gessel1984}, including the labeling convention needed for the
certificate. For $D\subseteq\{1,\ldots,n-1\}$ put
\[
 F_{n,D}=\sum_{\substack{1\leq a_1\leq\cdots\leq a_n\\
                         a_j<a_{j+1}\ (j\in D)}}
                         x_{a_1}\cdots x_{a_n}.
\]
For an ordinary bijective labeling $\omega:T\to\{1,\ldots,n\}$,
$K_{T,\omega}$ enumerates maps $f:T\to\mathbb Z_{>0}$ that are weakly
order-preserving and satisfy $f(s)<f(t)$ whenever $s<t$ and
$\omega(s)>\omega(t)$. A natural labeling has no such inversions, so its
enumerator is the label-independent all-weak function $K_T$.

\begin{lemma}\label{lem:expansion}
For any finite ordinarily labeled poset,
\begin{equation}\label{eq:expansion}
 K_{T,\omega}=\sum_{\pi\in\LE(T)}F_{n,\Des_\omega(\pi)}.
\end{equation}
In particular its fundamental coefficients are nonnegative integers.
\end{lemma}

\begin{proof}
Sort the vertices of a map $f$ by increasing value, breaking ties by
increasing $\omega$-label. The resulting word is a linear extension: a
comparable pair with equal values must have increasing labels. For a fixed
word, the value sequences are weakly increasing and strictly increase at
each label descent. Conversely, any such sequence gives an allowed map.
If a comparable pair has decreasing labels, the segment between its two
positions contains a descent, forcing a strict increase in values. Thus
the allowed sequences give exactly its fundamental summand, and every map
occurs once.
\end{proof}

For the necessity argument, choose a natural labeling of each input poset
by placing every foot $[l,h]$ immediately after $c_l$ and before $c_{l+1}$,
with lower-endpoint-zero feet before $c_1$. Within a common lower endpoint,
fix any order. This is natural by \eqref{eq:foot-comparison}; the endpoint
relations are also respected. This labeling is a proof device; the
all-weak enumerator itself does not depend on the choice.

For a weakly increasing list of gaps $1\leq j_1\leq\cdots\leq j_\ell\leq k$
define
\begin{equation}\label{eq:phi}
 \Phi(j_1,\ldots,j_\ell)=\{j_r+r-1:1\leq r\leq\ell\}.
\end{equation}
These positions are strictly increasing. The map is a bijection onto the
$\ell$-subsets of $\{1,\ldots,k+\ell-1\}$. Indeed its ordered output
$d_1<\cdots<d_\ell$ recovers $j_r=d_r-r+1$; conversely every such subset
gives $1\leq j_r\leq k$ and $j_{r+1}\geq j_r$. The empty case is included.

\begin{lemma}\label{lem:max-descent}
No term of $K_P$ has more than $\ell$ descents. Its $\ell$-descent layer is
encoded by $H_P$ in \eqref{eq:product}:
the coefficient of $x_{j_1}\cdots x_{j_\ell}$ for sorted gaps is the
coefficient of $F_{k+\ell,\Phi(j_1,\ldots,j_\ell)}$ in $K_P$.
Thus the two coefficient arrays correspond under the bijection $\Phi$.
\end{lemma}

\begin{proof}
In a linear extension let the gap of a foot be the number $t$ of spine
vertices preceding it. Its endpoint constraints give $l_i\leq t\leq h_i-1$.
For $t\geq1$ group $c_t$ with all $m$ feet in the following gap. The next
spine element, if present, has larger label than every foot in that gap,
so the block contributes at most $m$ descents and its outgoing boundary
contributes none. It contributes $m$ exactly when its $m+1$ labels are
strictly decreasing. This requires $l_i<t$ for every foot in the block
and uniquely orders those feet. If gap zero contains $m>0$ feet, it has
at most $m-1$ descents and no descent into $c_1$: all those feet have lower
endpoint zero and labels below $c_1$. Summing the bounds proves the global
bound and shows that equality requires gap zero to be empty and
\begin{equation}\label{eq:gap-choice}
 l_i+1\leq t_i\leq h_i-1
\end{equation}
for every foot, with decreasing labels in each occupied gap.

Conversely, every independent choice \eqref{eq:gap-choice} gives a legal
extension in that order. Besides respecting the endpoints, it respects
all foot comparisons: if $e_i<e_j$, then
\[
 t_i\leq h_i-1<l_j+1\leq t_j.
\]
Comparable feet therefore never share a chosen gap. Each assignment to
the distinct feet gives exactly one extension, and different assignments
give different extensions. This also accounts for the correct multiplicity
when intervals repeat. If the chosen gaps are sorted as $j_1,\ldots,j_\ell$,
the descent immediately before the $r$th foot is at $j_r+r-1$.
The product in \eqref{eq:product} counts precisely these assignments.
For $\ell=0$, the empty product and empty descent set give the unique
extension of the spine.
\end{proof}

\begin{proposition}\label{prop:necessity}
Monomial-support containment $\operatorname{supp}(H_P)\subseteq
\operatorname{supp}(H_Q)$ implies all window inequalities in
Theorem~\ref{thm:main}. Fundamental-support containment also implies them.
\end{proposition}

\begin{proof}
For a window $[p,q]$ let
$A(p,q)=\{p+1,\ldots,q-1\}\cap\{1,\ldots,k\}$.
The minimum total exponent in variables indexed by $A(p,q)$, over monomials
in the support of $H_P$, is exactly $C_P(p,q)$. Every interval contained in
$[p,q]$ forces its nonempty interior gap set into $A(p,q)$. An interval
not contained there has an available gap outside it: if $l_i<p$, choose
$l_i+1\leq p$; if $h_i>q$, choose $h_i-1\geq q$. Such choices can be made
independently for all feet. This proves the minimum formula, including
empty windows and empty foot families.

Under monomial-support containment, a minimum over the smaller support is
at least the corresponding minimum over the larger one.
Consequently $C_P(p,q)\geq C_Q(p,q)$ for every window.
Lemma~\ref{lem:max-descent} and the bijection $\Phi$ show that containment
of the fundamental supports implies this monomial-support containment.
\end{proof}

\section{A constructive switch reduction}

The required generator order is classical \cite[Section 3, Theorem 3.1]{Brualdi}. We include a direct constructive proof, supplied in the review of Revision~1, to make the argument self-contained and fix the switch direction.

\begin{lemma}[Directed integer-matrix switches]\label{lem:matrix}
Let $A,B$ be nonnegative integer matrices with the same row and column sums, indexed by
$\{0,\ldots,m-1\}\times\{0,\ldots,n-1\}$.
Put
\[
 U_A(r,s)=\sum_{i\ge r,\,j\ge s}A_{ij}
 \qquad(0\le r\le m,\ 0\le s\le n),
\]
and similarly for $B$. Then $U_A\ge U_B$ at every threshold if and only if
$B$ is obtained from $A$ by finitely many unit switches
\[
 M\longmapsto M-e_{xy}-e_{uv}+e_{xv}+e_{uy},
 \qquad x<u,\quad y<v,
\]
where $e_{ij}$ is the unit matrix at $(i,j)$, and each switch removes
from two positive entries. Every intermediate matrix is
nonnegative and has the common margins; in the forward construction it
also satisfies $U_M\ge U_B$. No ordering of the margins is required.
\end{lemma}

\begin{proof}
Write $D=M-B$ and $E=U_M-U_B$, initially with $M=A$.
The equal margins and empty sums give
$E(0,s)=E(m,s)=E(r,0)=E(r,n)=0$, and
\[
 D(i,j)=E(i,j)-E(i+1,j)-E(i,j+1)+E(i+1,j+1).
\]
If $E=0$, this identity gives $M=B$. Otherwise let $u$ be the largest
row with a positive entry of $E$, and $v$ the largest column with
$E(u,v)>0$. All three forward neighbors in the displayed double
difference vanish, so $D(u,v)=E(u,v)\ge1$ and $M_{uv}\ge1$.
The zero boundaries imply $1\le u<m$ and $1\le v<n$.

Among all $0\leq a\leq u$, $0\leq b\leq v$ for which $E\ge1$ throughout
$[a,u]\times[b,v]$, choose one minimizing $a+b$. Such pairs exist,
and the zero boundaries imply $a,b\ge1$. Neither predecessor pair
$(a-1,b)$ nor $(a,b-1)$ has this property. Since the original box is
positive, there are $s'\in[b,v]$ and $r'\in[a,u]$ with
$E(a-1,s')=E(r',b-1)=0$. Telescoping the double differences gives
\[
 \sum_{i=a-1}^{r'-1}\sum_{j=b-1}^{s'-1}D(i,j)
 =E(a-1,b-1)+E(r',s')\ge1.
\]
Thus some cell $(x,y)$ in this rectangle has $D(x,y)\ge1$, hence
$M_{xy}\ge1$. It satisfies $x<u$ and $y<v$, so it and $(u,v)$ give a
legal switch. Its effect on $E$ is to subtract one exactly on
$[x+1,u]\times[y+1,v]$, a subset of the positive box. Therefore $E$
remains nonnegative, and the nonnegative integer
$\sum_{r=0}^{m}\sum_{s=0}^{n}E(r,s)$ decreases by
$(u-x)(v-y)\ge1$. The switch preserves nonnegative integer entries
and all margins. Integer induction terminates at $E=0$, hence at $B$.

Conversely, every such switch weakly decreases every upper orthant sum,
as the same rectangle calculation shows. A switch sequence therefore
implies $U_A\ge U_B$.
\end{proof}

The lemma concerns unrestricted nonnegative \emph{integer} entries, not the binary subclass. The matrix order is credited to the classical literature; the argument above is included for completeness.

\begin{proposition}\label{prop:generators}
The window inequalities in Theorem~\ref{thm:main} hold if and only if the
interval multiset of $Q$ can be obtained from that of $P$ by a finite
sequence of:
\begin{enumerate}[label=\textup{(\alph*)}]
\item widenings $[l,h]\mapsto[l',h']$ with $l'\leq l$ and $h'\geq h$;
\item exchanges
\begin{equation}\label{eq:exchange}
 \{[a,b],[c,d]\}\longmapsto\{[c,b],[a,d]\},\qquad
 0\leq c<a,\quad a+2\leq b<d\leq k+1.
\end{equation}
\end{enumerate}
Every intermediate multiset consists of exactly $\ell$ admissible intervals.
\end{proposition}

\begin{proof}
The case $\ell=0$ is immediate. For $\ell>0$ encode $[l,h]$ by
$(x,y)=(l,k+1-h)$. The admissible points form the downward-closed staircase
\begin{equation}\label{eq:staircase}
 0\leq x,y\leq k-1,\qquad x+y\leq k-1.
\end{equation}
Let $A_P(x,y)$ be the multiplicity matrix, and similarly for $Q$.
Its upper-orthant sum at real thresholds is
\[
 U_P(r,s)=\sum_{x\geq r,\,y\geq s}A_P(x,y)
          =C_P(r,k+1-s).
\]
If the proposed window has length less than two (or its endpoints are
reversed), the sum is zero by \eqref{eq:staircase}. Windows with $p\geq k$ or $q\leq1$ have zero count. Thus the window condition is exactly upper-orthant domination
of the two real matrices.

The original endpoint margins can differ. To obtain equal margins, adjoin
a dummy row and column, both indexed $-1$, before the real indices, and put
\begin{align*}
 B_P(x,y)&=A_P(x,y) &&(x,y\geq0),\\
 B_P(x,-1)&=\ell-\sum_y A_P(x,y) &&(x\geq0),\\
 B_P(-1,y)&=\ell-\sum_x A_P(x,y) &&(y\geq0),\\
 B_P(-1,-1)&=0.
\end{align*}
All entries are nonnegative integers. Each real row and column has sum
$\ell$; the dummy row and column each have sum $(k-1)\ell$. The same
construction for $Q$ therefore gives identical margins
\[
 ((k-1)\ell,\ell,\ldots,\ell)
\]
and total $N=(2k-1)\ell$. The margins are already nonincreasing. For
real thresholds the padded upper-orthant sums are the original ones;
if a threshold is $-1$, the sum is determined by the common margins.

Apply Lemma~\ref{lem:matrix} to these padded matrices, translating all
indices by one to its zero-based convention. The upper-orthant domination
and common margins are exactly its hypotheses. It gives a sequence of
unit diagonal-to-antidiagonal switches from $B_P$ to $B_Q$, with every
intermediate upper-orthant difference nonnegative.
We must check that its intermediate real blocks remain admissible interval
multisets. The dummy corner cannot be created by such a switch, and a
switch involving both dummy coordinates would have to remove a unit
there. Since it starts at zero, such a switch is impossible. A switch
using only the dummy row moves a real point to a smaller $y$, hence widens
its upper endpoint. A switch using only the dummy column moves a real
point to a smaller $x$, hence widens its lower endpoint.

A switch with four real positions removes
$(c,k+1-d)$ and $(a,k+1-b)$ with $c<a$ and $b<d$, and adds
$(c,k+1-b)$ and $(a,k+1-d)$. It is exactly \eqref{eq:exchange}.
The removed high-high point is admissible, so $a+2\leq b$.
Each added point is coordinatewise at most that high-high point and
therefore remains in \eqref{eq:staircase}. The dummy-coordinate moves
also stay in this downward-closed staircase. All permitted switches
preserve the real mass $\ell$. This proves the claimed decomposition
with legal intermediate intervals, including multiplicities.

Conversely, a widening weakly decreases every contained-window count.
For an exchange the difference of the counts before and after is
\[
 (\one_{p\leq a}-\one_{p\leq c})
 (\one_{b\leq q}-\one_{d\leq q}),
\]
which is one when $c<p\leq a$ and $b\leq q<d$, and zero otherwise.
Hence every generator has the required direction.
\end{proof}

\section{A positive certificate in arbitrary context}

A widening removes order constraints on the same vertices. A natural
labeling of its more constrained source is also natural for the target,
and the source's linear extensions form a subset of the target's.
Equation~\eqref{eq:expansion} proves fundamental positivity. This argument
also covers foot comparisons lost through transitive closure.

The exchange requires more: arbitrary unchanged feet can interact with
both exchanged feet. The following identity supplies that context uniformly.

\begin{lemma}\label{lem:context}
Let $R$ be any multiset of context intervals satisfying \eqref{eq:domain},
with distinct foot vertices. Let $P$ have $R$ together with $[a,b],[c,d]$,
and $Q$ have $R$ together with $[c,b],[a,d]$, with parameters as in
\eqref{eq:exchange}. There is an ordinarily labeled poset $(T,\omega)$ on
$k+|R|+2$ vertices for which
\begin{equation}\label{eq:certificate}
 K_Q-K_P=K_{T,\omega}.
\end{equation}
It retains the spine and context generators, adds two vertices $u,v$ with
\begin{equation}\label{eq:T-generators}
 c_c<u<c_a,\qquad c_b<v<c_d,
\end{equation}
omits the first relation if $c=0$ and the last if $d=k+1$, and makes just
$f(u)<f(c_a)$ and $f(c_b)<f(v)$ strict. All remaining requirements are
weak or consequences of these requirements.
\end{lemma}

\begin{proof}
First restrict all values to $\{1,\ldots,m\}$, for any $m\geq1$.
Fix weak spine values $1\leq t_1\leq\cdots\leq t_k\leq m$ and set
$t_0=1$, $t_{k+1}=m$. Write
\[
 I[l,h]=\sum_{t_l\leq j\leq t_h}x_j,
 \qquad B_R(t)=\prod_{[l,h]\in R}I[l,h].
\]
The choices for distinct feet are independent once the spine is fixed.
Indeed, their endpoint bounds already imply every transitive foot-foot
inequality. Repeated intervals therefore give ordinary repeated factors.
Set
\[
 X=\sum_{t_c\leq j<t_a}x_j,\qquad
 Y=\sum_{t_a\leq j\leq t_b}x_j,\qquad
 Z=\sum_{t_b<j\leq t_d}x_j.
\]
Empty sums are zero, so coincident spine values are included. The four
interval sums are $I[c,b]=X+Y$, $I[a,d]=Y+Z$, $I[a,b]=Y$, and
$I[c,d]=X+Y+Z$. Consequently
\begin{equation}\label{eq:cancellation}
 I[c,b]I[a,d]-I[a,b]I[c,d]
       =(X+Y)(Y+Z)-Y(X+Y+Z)=XZ.
\end{equation}
Multiplying by $B_R(t)\prod_{i=1}^k x_{t_i}$ and summing over spine values
shows that the difference enumerates exactly the maps on $T$ with the
two stated strict requirements. The absent-endpoint cases are built in:
$X$ starts at one when $c=0$, and $Z$ ends at $m$ when $d=k+1$.

It remains to realize those requirements by an ordinary labeling; an
arbitrary weak/strict edge prescription alone would not suffice.
Give $c_i$ provisional real label $i$. Give each context foot $r=[l,h]$
a distinct label in $(l+7/16,l+9/16)$, and give $u,v$ labels
$a+1/4,b-1/4$, respectively. These labels are all distinct. Standardize
their order to $\{1,\ldots,k+|R|+2\}$.
We check every possible kind of comparable pair:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Spine labels increase. A context foot is above exactly the spine
vertices with indices at most $l$, and below exactly those with indices
at least $h$. Its label lies between $l$ and $h$, so these comparisons
have increasing labels.
\item For context feet $r=[l,h]<r'=[l',h']$, we have $h\leq l'$.
The label of $r$ is less than $h$, and that of $r'$ is greater than $l'$.
Thus their labels increase. Repeated intervals are incomparable.
\item The spine vertices below $u$ have indices at most $c<a$.
Those above $u$ have indices at least $a$. The pair $u<c_a$ is inverted;
all the other such pairs have increasing labels.
\item The spine vertices below $v$ have indices at most $b$.
The pair $c_b<v$ is inverted; all the others have increasing labels.
The vertices above $v$ have indices at least $d>b$ and larger labels.
\item A comparison $u<r=[l,h]$ occurs exactly when $a\leq l$;
then the provisional label of $r$ is greater than
$l+7/16\geq a+7/16>a+1/4$.
A comparison $r<u$ occurs exactly when $h\leq c$;
then its label is less than $h\leq c<a+1/4$.
\item A comparison $r=[l,h]<v$ occurs exactly when $h\leq b$.
Here $l\leq b-2$, so its label is less than
$l+9/16\leq b-23/16<b-1/4$.
A comparison $v<r$ occurs exactly when $d\leq l$, which also gives
increasing labels.
\item Finally $u<v$ through the spine, and
$a+1/4<b-1/4$ because $b\geq a+2$. There is no comparison $v<u$.
\end{enumerate}
The endpoint descriptions used in these checks exhaust the transitive
relations. Every non-spine vertex has at most one generating lower neighbor and one generating upper neighbor, both on the spine. A path between distinct feet must therefore pass through the spine. Every detour from one spine vertex through a foot returns to
a strictly higher spine index, including the detours through $u$ and $v$.
A path from $u$ to the context must first enter the spine at $c_a$,
and a path to $u$ must leave it at or below $c_c$; the analogous thresholds
for $v$ are $b,d$. Extra context feet cannot change those thresholds or
the context's original comparisons.

Hence the only comparable label inversions are $u<c_a$ and $c_b<v$.
The finite-alphabet enumerator obtained from \eqref{eq:cancellation} is
exactly $K_{T,\omega}$ restricted to that alphabet. Equality for every $m$
proves \eqref{eq:certificate} as an identity of degree-$k+|R|+2$ formal
quasisymmetric functions. Lemma~\ref{lem:expansion} proves its fundamental
positivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $\ell=0$, both functions are the enumerator of the same chain and the
assertions hold. In general Proposition~\ref{prop:generators} decomposes
(i) into widenings and exchanges. Widenings are positive by extension
containment, and every exchange is positive by Lemma~\ref{lem:context} in
the full unchanged context. Telescoping proves (i)$\Rightarrow$(ii).
By Lemma~\ref{lem:expansion} both input functions have nonnegative
fundamental coefficients, so (ii)$\Rightarrow$(iii).
Lemma~\ref{lem:max-descent} and the bijection $\Phi$ give (iii)$\Rightarrow$(iv), and Proposition~\ref{prop:necessity} gives (iv)$\Rightarrow$(i).
\end{proof}

\begin{example}\label{ex:small}
Take $k=4$ with no context, and let $P$ have intervals $[1,3],[0,4]$ and
$Q$ have $[0,3],[1,4]$. This is \eqref{eq:exchange} with
$(c,a,b,d)=(0,1,3,4)$. Its certificate is the chain
\[
 u<c_1<c_2<c_3<v<c_4.
\]
The provisional labels in the proof are, in this order,
$5/4,1,2,3,11/4,4$. They have descents exactly at positions $1,4$.
The chain has one linear extension, giving
\[
 K_Q-K_P=F_{6,\{1,4\}}.
\]
The cancellation thus has an explicit positive remainder even in this
smallest displayed instance.
\end{example}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
Theorem~\ref{thm:main} covers precisely the all-weak interval-foot inputs
\eqref{eq:domain}--\eqref{eq:generators} at common $k,\ell$. It allows
arbitrary multiplicities and every transitive foot comparison, but no extra
foot-foot generators. It makes no comparison across different spine lengths
or foot counts and no claim for arbitrary mixed labelings. A possible further
direction is to identify which mixed-label input classes admit a comparable
criterion; the mixed-label certificate alone does not prove such an
extension. The published two-foot Version~1 \cite{Twofoot} is a separate,
preserved article; this manuscript supplies a new general proof rather than
altering that earlier edition.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version~2.6, editorial edition~2
\cite{AIMR}, as the research and verification protocol. Theorem~\ref{thm:main},
Propositions~\ref{prop:necessity} and~\ref{prop:generators}, and
Lemmas~\ref{lem:max-descent} and~\ref{lem:context} have candidate status.
Their support consists of the complete written arguments, participating AI
examination, substantive adversarial AI review of Revision~1, and finite
exact diagnostics. The constructive matrix argument is now proved in the
manuscript, so no uninspected external matrix proof is a premise of the
criterion. Classical results and methods retain their citations. These
arguments have not acquired an established-status verification route:
no qualified human examination or unrestricted mechanical verification is
recorded. No finite-to-universal computational reduction is asserted. The
support's assurance record distinguishes written proofs, actual review,
and finite checks; the protocol is not external accreditation.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex agents contributed proof development, programming, literature
assessment, participating criticism, and exposition. Claude (Anthropic)
provided the earlier constructive window exploration and substantive adversarial review of Revision~1, including the constructive matrix argument used here. The supporting report records the actual examined scope, later affected checks and independence limits; no examination of these exact successor bytes is implied. The author directed the scope and commissioned the work and retains
responsibility for corrections and any release decision. No human mathematical
examination, including a qualified human reading without prior briefing,
is recorded. Participating AI checks are not independent human examination.
The support records actual examination, exposure and the exact-edition exposition checks.

\paragraph{Tools and computational resources.}
The finite diagnostic programs use Python standard-library code and exact
integer arithmetic. At $k=5$ with four distinct feet, all $1\,800$
predeclared exchanges with arbitrary two-foot spectator multisets were
checked coefficientwise. Their $2\,066$ distinct interval multisets were
checked by order-ideal dynamic programming and direct linear extensions,
and all their maximum-descent layers agreed with \eqref{eq:product}.
The certificate identity was checked on the same $1\,800$ exchanges using another valid ordinary labeling with the same two strict relations. Separately checked reviewer programs examine the printed rational labeling; the report records the signed-coefficient validation and exact finite scope.
These finite comparisons include repetitions and transitive foot
comparabilities; they do not establish the general lemmas. The retained
code includes positive baselines and a reversed negative comparison.
No solver or proof assistant was used. The diagnostic mathematics requires
no accelerator, network, or external AI service; exact environments,
resource safeguards, measured costs, and replay limits are in the report.

\paragraph{Reproducibility and supporting material.}
The accompanying \nolinkurl{PPARTITION_WINDOW_SUPPORT_V1.zip}, Version~1,
contains the source and the \emph{Verification and Reproducibility Report}
at \nolinkurl{report/VERIFICATION_REPORT.md}. Its root \texttt{README.md}
directs readers to the mathematical argument, compact evidence checks, and
full regeneration of the finite diagnostics, with their distinct scopes and
dependencies. Successful replay and manifest agreement establish neither
the unrestricted proof nor originality. The source record identifies the
versions actually examined, the bounded attribution and active-project
assessment, and deliberate searches of both aiXiv services with their
coverage and retry limits. No worldwide priority clearance is asserted.

\paragraph{Reuse and declarations.}
Original text and code are offered under CC0~1.0 Universal. Cited works
and other third-party material retain their applicable rights.

\paragraph{Corrections.}
Reports identifying this revision and the affected statement may be sent
through \url{https://tally.so/r/XxVr7O}. The author is responsible for
investigating mathematical and material exposition reports under the
process identified in the assurance record. Released editions will be
preserved and substantive corrections linked to the versions they affect.

\end{document}